\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype}
\usepackage[margin=1.04in]{geometry}
\usepackage{xcolor,etoolbox}
\usepackage[colorlinks=true,allcolors=blue!45!black,hypertexnames=false]{hyperref}
\makeatletter
\patchcmd{\@maketitle}{\null}{\relax}{}{}
\patchcmd{\@maketitle}{\vskip 2em}{\vskip 0pt}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .6em}{}{}
\patchcmd{\@maketitle}{\vskip 1em}{\vskip .35em}{}{}
\makeatother
\allowdisplaybreaks
\hypersetup{pdftitle={Normality of successive derivatives and Rubel's MacLane points},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\title{Normality of successive derivatives and Rubel's MacLane points}
\author{Christopher D. Long}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For $f$ analytic in a plane domain $G$ let $M(f)$ be the open set of points near which the derivatives $f^{(n)}$
form a normal family. Rubel (Problem 7.79 in \emph{Research Problems in Function Theory}) asked whether $M(f)$ must be
connected, whether it must be simply connected when $G$ is, and whether it can be an arbitrary open subset of $G$. We show that
every open subset of every domain occurs, already for entire functions of exponential type exactly one. For the normalised
derivatives $f^{(n)}/n!$, which Rubel also proposed, the answers differ. If $d(z)$ is the radius of convergence of the Taylor series of $f$ at
$z$, the set of normality never meets $\{d=1\}$. It consists of $\{d>1\}$, where $f^{(n)}/n!\to0$, and an open part of $\{d<1\}$, where
$f^{(n)}/n!\to\infty$. So it cannot be prescribed arbitrarily. It can still be disconnected, and it can fail to be simply connected in a disc:
for $f(z)=\sum_{k\ge0}(2z)^{2^k}$ in $|z|<\frac12$ it is exactly the annulus $\frac1{16}<|z|<\frac18$.
\end{abstract}

\section{Results}
Normality is in the sense of Montel, with $\infty$ allowed as a limit. For $f$ analytic in a domain $G\subset\C$ let $M(f)$ be the set of $z_0\in G$ such that
$\{f^{(n)}:n\ge0\}$ is normal in a neighbourhood of $z_0$, and let $M_*(f)$ be the same set for $F_n=f^{(n)}/n!$.
Both are open. Rubel's questions \cite[Problem 7.79]{HL} are those in the abstract. For the historical connection with normal families see MacLane \cite{M}. We treat holomorphic functions throughout.

\begin{theorem}\label{A}
For every closed set $E\subset\C$ there is an entire function $f$ of exponential type exactly $1$ with
$M(f)=\C\setminus E$. Moreover $f^{(n)}\to\infty$ locally uniformly on $\C\setminus E$.
\end{theorem}

\begin{corollary}
Let $G$ be a domain and $U\subset G$ open. There is an entire $f$ whose restriction to $G$ has $M(f|_G)=U$.
\end{corollary}
\begin{proof}
Apply Theorem \ref{A} to the closure $E$ of $G\setminus U$ in $\C$. As $G\setminus U$ is relatively closed, $E\cap G=G\setminus U$. Normality is local.
\end{proof}

So $M(f)$ need be neither connected nor simply connected, and nothing can be said about it beyond openness. A simple example is $f(z)=\cosh2z$: the derivatives are
$2^n\cosh2z$ and $2^n\sinh2z$, so $M(f)$ is the plane without the points $i\pi k/4$, $k\in\mathbb Z$.

For $z\in G$ let $d(z)\in(0,\infty]$ be the radius of convergence of the Taylor series of $f$ at $z$.

\begin{theorem}\label{B}
Let $\Omega$ be a component of $M_*(f)$. Either $F_n\to0$ locally uniformly on $\Omega$ and $\Omega\subset\{d>1\}$, or $F_n\to\infty$ locally uniformly on
$\Omega$ and $\Omega\subset\{d<1\}$. Furthermore $\{d>1\}\subset M_*(f)$. In particular $M_*(f)\cap\{d=1\}=\emptyset$.
\end{theorem}

Thus $M_*(f)$ contains every $z\in G$ with $\operatorname{dist}(z,\partial G)>1$, and $M_*(f)=G$ if $f$ is entire, so it is not arbitrary in general.
For $f(z)=1/(1-z)$ in the unit disc, $F_n(z)=(1-z)^{-n-1}$ and
$M_*(f)$ is the disc without the arc $|1-z|=1$, which is disconnected.

\begin{theorem}\label{C}
For $f(z)=\sum_{k\ge0}(2z)^{2^k}$ in $G=\{|z|<\frac12\}$ we have $M_*(f)=\{\frac1{16}<|z|<\frac18\}$.
\end{theorem}

\paragraph{Relation to earlier work.} P\'olya's \emph{final set} consists of the points all of whose neighbourhoods contain zeros of infinitely many $f^{(n)}$.
Edrei and MacLane \cite{EM} proved that every compact subset of the sphere containing $\infty$ is the final set of an entire function, in the sense of accumulation on the sphere. Theorem \ref{A} has the same geometric freedom, and zeros are likewise placed at a sequence
accumulating on $E$. A zero-free neighbourhood does not by itself give normality, so we also need $f^{(n)}\to\infty$ off $E$.
We obtain this from slowly varying Taylor coefficient ratios. Hayman and Hinkkanen \cite{HH} study normality for scaled ratios of consecutive derivatives. Meyrath and M\"uller \cite{MM} study successive derivatives on the final set of meromorphic functions. Our prescription concerns the derivatives themselves, with a uniform lower estimate away from the prescribed closed set. For a Hadamard gap series, Gethner \cite{Ge} showed that the part of the final set in the open disc of convergence is the origin together with a union of concentric
circles. In Theorem \ref{C} normality also fails throughout $0<|z|\le\frac1{16}$, for a different reason: there $F_n$ is large for some $n$ and small for others.

\section{Proof of Theorem \ref{A}}
\paragraph{Choice of parameters.}
If $E\ne\emptyset$, let $\{e_j\}$ be a countable dense subset of $E$ and choose $p_k\in\C\setminus\{0\}$, $k\ge1$, with $|p_k-e_{j(k)}|\le1/k$, where $j(k)$ takes every
value infinitely often. If $E=\emptyset$ take $p_k=k$. In both cases the set of finite limit points of $(p_k)$ is $E$.
Set $J_0=1$, $\delta_0=1/2$ and $s_k=1+1/k$. For $k\ge1$ choose successively
\begin{itemize}
\item $J_k\ge J_{k-1}$ with $2\sum_{m>J_k}(2k)^m/m!\le\frac18e^{-2k}$;
\item $\delta_k\in(0,\delta_{k-1}]$ with $\bigl((1-\delta_k)^{-J_k^2}-1\bigr)e^{2k}\le\frac18e^{-2k}$ and $(1-\delta_k)^{J_k}>\frac12$;
\item $\varepsilon_k=\frac18e^{-3k}\min(1,|p_k|)$, and $I_k$ minimal with $s_k(1-\delta_k)^{I_k}\le\varepsilon_k$. Then $I_k\ge J_k$.
\end{itemize}

\paragraph{The function.} Let $f(z)=\sum c_nz^n/n!$ with $c_0=1$, and prescribe the ratios $a_n=c_{n+1}/c_n$. They form an initial plateau of twos, then stage $1$, stage $2$, and so on. Stage $k$ starts with the list
\[
 s_k,\;s_k(1-\delta_k),\;\ldots,\;s_k(1-\delta_k)^{I_k},
 \quad-1/p_k,\quad
 s_k(1-\delta_k)^{I_k},\;\ldots,\;s_k(1-\delta_k),\;s_k .
\]
Append a finite geometric progression from $s_k$ to $s_{k+1}$ with common ratio at least $1-\delta_k$, then $L_k$ copies of $s_{k+1}$. The transition has all terms greater than one. The choice $I_k\ge J_k$ follows from $s_k(1-\delta_k)^{J_k}>1/2$.
Let $n_k$ be the index of the ratio $-1/p_k$, which we call \emph{special}. The other ratios lie in $(0,2]$. A special ratio is preceded by one of size at most
$\varepsilon_k\le|p_k|$, and the product of the two has modulus at most $1$. Hence
\begin{equation}\label{prod}
\Bigl|\prod_{i<m}a_{n+i}\Bigr|\le2^m\quad(n\text{ not special}),\qquad \Bigl|\prod_{i<m}a_{n_k+i}\Bigr|\le\frac{\varepsilon_k}{|p_k|}2^{m-2}\quad(m\ge2).
\end{equation}
In particular $|c_n|\le2^n$, so $f$ is entire. From the beginning of stage $k$ onward every ordinary ratio is at most $s_k$ and every special ratio can be grouped with its predecessor. Thus $|c_n|\le C_k s_k^n$ for all $n$, and $|f(z)|\le C_k e^{s_k|z|}$. Letting $k\to\infty$ gives type at most one. The part of stage $k$ before its plateau depends only on $k,\delta_k,\varepsilon_k,p_k$, and multiplies $c$ by partial products bounded below by some
$\pi_k>0$. So we may choose the length of the preceding plateau (of height $s_k>1$, either the initial one or $L_{k-1}$) so large that
\begin{equation}\label{big}
|c_n|\ge A_k:=4k\,e^{2k}\qquad\text{for every index }n\text{ in stage }k.
\end{equation}

\paragraph{Estimates in stage $k$.} We have $f^{(n)}(z)/c_n=\sum_{m\ge0}\bigl(\prod_{i<m}a_{n+i}\bigr)z^m/m!$. Let $n$ be in stage $k$ and $|z|\le k$. (The finitely many $n$ in the initial plateau play no role.)

\emph{(1) No special index in $[n,n+J_k)$.} Consecutive ratios in this range have quotient between $1-\delta_k$ and $(1-\delta_k)^{-1}$, also if the range
runs into stage $k+1$, because $\delta_{k+1}\le\delta_k$. So for $m\le J_k$ the product differs from $a_n^m$ by at most $2^m\bigl((1-\delta_k)^{-J_k^2}-1\bigr)$. For $m>J_k$ both are at most $2^m$ by \eqref{prod}. By the choice of $J_k$ and $\delta_k$,
$|f^{(n)}(z)/c_n-e^{a_nz}|\le\frac14e^{-2k}$. As $|e^{a_nz}|\ge e^{-2k}$, \eqref{big} gives $|f^{(n)}(z)|\ge3k$.

\emph{(2) $n<n_k<n+J_k$.} (The special index of stage $k+1$ is not within $J_k$ of stage $k$, since $I_{k+1}\ge J_{k+1}\ge J_k$.) As $J_k\le I_k$, $n$ lies in the descending part and $a_n\le\varepsilon_k(1-\delta_k)^{-J_k}\le2\varepsilon_k$. If $n+1\ne n_k$, the product of $m\ge1$ ratios is at most $2\varepsilon_k2^{m-1}$. If $n+1=n_k$, it is at most
$\varepsilon_k$ for $m=1$ and $\varepsilon_k|p_k|^{-1}2^{m-2}$ for $m\ge2$. With $\varepsilon_k\le\frac18e^{-3k}\min(1,|p_k|)$ we get
$|f^{(n)}(z)/c_n-1|\le\frac18e^{-3k}e^{2k}\le\frac18$, so again $|f^{(n)}(z)|\ge3k$.

\emph{(3) $n=n_k$.} By \eqref{prod},
\begin{equation}\label{special}
\Bigl|\frac{f^{(n_k)}(z)}{c_{n_k}}-\Bigl(1-\frac z{p_k}\Bigr)\Bigr|\le\frac{\varepsilon_k}{|p_k|}e^{2k}\le\tfrac18e^{-k}\qquad(|z|\le k).
\end{equation}

The cases are exhaustive: a special index in $(n,n+J_k)$ is $n_k$ by the remark in (2).

\paragraph{Points off $E$.} Let $z_0\notin E$. There is $r>0$ with $|z-p_k|\ge r$ for $|z-z_0|\le r$ and all large $k$. There
\[\Bigl|1-\frac z{p_k}\Bigr|\ge\frac{|z-p_k|}{|z|+|z-p_k|}\ge\frac r{|z_0|+2r}.\]
By \eqref{big}, \eqref{special} and cases (1), (2), $f^{(n)}\to\infty$ uniformly on $|z-z_0|\le r$. So $z_0\in M(f)$.

\paragraph{Points of $E$.} Let $z_0\in E$ and let $N$ be a disc about $z_0$. Along a subsequence $p_k\to z_0$. By \eqref{special}, $p_kf^{(n_k)}(z)/c_{n_k}\to z_0-z$ uniformly on $N$. By Hurwitz's theorem
$f^{(n_k)}$ has a zero $\zeta_k\to z_0$, while at each point of $N\setminus\{z_0\}$ we have $|f^{(n_k)}|\to\infty$, because $|c_{n_k}/p_k|\to\infty$. No subsequence converges locally uniformly on $N$ to an analytic function or to $\infty$. So $z_0\notin M(f)$. \qed

\begin{remark}
The type is exactly one. Indeed, for a bound $|f(z)|\le C e^{\sigma |z|}$ with $0<\sigma<1$, Cauchy's estimate on circles of radius $n/\sigma$ gives
$|f^{(n)}(z)|\le C e^{\sigma|z|} n! (e\sigma/n)^n=O(\sqrt n\,\sigma^n)$
locally uniformly. This contradicts \eqref{big} at zero even for $E=\C$. In particular, type below one forces normality everywhere.
\end{remark}

\section{Proof of Theorem \ref{B}}
If $d$ is infinite at one point, $f$ extends to an entire function, $F_n\to0$ locally uniformly and $M_*(f)=G=\{d>1\}$. So let $d$ be finite. It is continuous, and
\begin{equation}\label{min}
\text{every } z\in G\text{ is a limit of points } z'\text{ with } d(z')<d(z).
\end{equation}
Indeed, there is a singular point $\zeta$ of the Taylor sum at $z$ with $|\zeta-z|=d(z)$, and $d(z')\le|\zeta-z'|<d(z)$ for $z'$ on the segment from $z$ to $\zeta$ near $z$. Recall $\limsup|F_n(z)|^{1/n}=1/d(z)$.

\emph{The set $\{d>1\}$.} If $d(z_0)>1$, Cauchy's estimates give $F_n\to0$ uniformly near $z_0$, so $z_0\in M_*(f)$.

\emph{Dichotomy.} Suppose $F_n$ does not tend to $\infty$ locally uniformly on $\Omega$. By normality there is a subsequence converging locally uniformly to an analytic function $g$.
Let $K\subset\Omega$ be compact and connected, let $K_\delta\subset\Omega$ be its closed $\delta$-neighbourhood, let $w\in K$ and $A=1+\max_K|g|$. By normality there is $B$ such that
$|F_n(w)|\le A$ implies $|F_n|\le B$ on $K_\delta$. In that case Cauchy's estimate gives
\[|F_{n+1}|=\frac{|F_n'|}{n+1}\le\frac B{\delta(n+1)}\quad\text{on }K,\]
which is at most $A$ for $n\ge n_1$. Since $|F_n(w)|\le A$ for some $n\ge n_1$, this persists for all later $n$, and $F_n\to0$ uniformly on $K$. As $K$ is arbitrary, $F_n\to0$ locally uniformly on $\Omega$.

\emph{Location.} If $F_n\to0$ on $\Omega$, then $d\ge1$ on $\Omega$, and $d>1$ by \eqref{min}. If $F_n\to\infty$ on $\Omega$, then $d\le1$ on $\Omega$. Suppose $d(z_0)=1$ with $z_0\in\Omega$. On a disc of
radius $2r$ about $z_0$ and for large $n$ the functions $u_n=\frac1n\log|F_n|$ are positive and harmonic, and $\limsup u_n(z_0)=0$. By Harnack's inequality $u_n\to0$ on the disc of radius $r$, so $d\ge1$ there, against \eqref{min}. \qed

\section{Proof of Theorem \ref{C}}
The unit circle is a natural boundary of $\sum_{k\ge0}w^{2^k}$, since at every dyadic root of unity the tail tends radially to positive infinity and these roots are dense. Thus $d(z)=\frac12-|z|<1$, so by Theorem \ref{B} a point of $M_*(f)$ has a neighbourhood on which $F_n\to\infty$ uniformly. Put $x=2|z|$ and first assume $0<x<1$. For $n\ge1$ let $N$ be the power of $2$ with $\frac N2<n\le N$. Then
\[F_n(z)=\sum_{i\ge0}T_i,\quad T_i=2^n\binom{2^iN}{n}(2z)^{2^iN-n},\qquad
\Bigl|\frac{T_{i+1}}{T_i}\Bigr|=\frac{\binom{2P}{n}}{\binom Pn}x^P,\quad P=2^iN.\]
The quotient $\binom{2P}n/\binom Pn=\prod_{j<n}\frac{2P-j}{P-j}$ increases with $n\le P$, so it is at most $\binom{2P}P\le4^P$ and $|T_{i+1}/T_i|\le(4x)^P$.

\emph{The annulus.} Let $\frac18<x_1\le x\le x_2<\frac14$. Then $F_n=T_0(1+o(1))$ uniformly. Now $\log\bigl(2^n\binom Nnx^{N-n}\bigr)$ is a concave function of the integer $n\in[\frac N2,N]$, so
\[|T_0|\ge\min\Bigl(2^N,\;2^{N/2}\binom N{N/2}x^{N/2}\Bigr)\ge\min\Bigl(2^N,\frac{(8x_1)^{N/2}}{N+1}\Bigr)\to\infty .\]
Thus $F_n\to\infty$ locally uniformly on $\frac1{16}<|z|<\frac18$, which therefore lies in $M_*(f)$.

\emph{Inside.} Let $0<x<\frac18$. For $n=N$, $|F_N|\ge\frac12 2^N$ for large $N$. For $n=\frac N2+1$,
\[|F_n|\le2|T_0|\le2\cdot2^{N/2+1}2^Nx^{N/2-1}=\frac4x(8x)^{N/2}\to0.\]
So $F_n$ tends neither to $\infty$ nor to $0$ at $z$, and $z\notin M_*(f)$ by Theorem \ref{B}. The complement of $M_*(f)$ is closed in $G$, so $z=0$ and $|z|=\frac1{16}$ are excluded too.

\emph{Outside.} Let $h(s)=2\mathcal H(s/2)-\mathcal H(s)$, $\mathcal H(s)=-s\log s-(1-s)\log(1-s)$. If $n/P\to s$ then $\frac1P\log\bigl[\binom{2P}n/\binom Pn\bigr]\to h(s)$. Since $h'(s)=\log\frac{2-s}{1-s}>0$, $h$ increases from $h(0)=0$ to $h(1)=\log4$. Let $\frac14<x_0<1$ and choose $s\in(0,1)$ with $h(s)=-\log x_0$. Take $P=2^k\to\infty$ and
$n=\lceil sP\rceil$. Index the terms of $F_n$ as $T_i=2^n\binom{2^iP}n(2z)^{2^iP-n}$, $2^iP\ge n$, where $i$ may be negative. Then
\[\frac1{2^iP}\log\Bigl|\frac{T_{i+1}}{T_i}\Bigr|\to\log x+h(2^{-i}s),\]
which at $x=x_0$ is positive for $i<0$, zero for $i=0$ and negative for $i>0$. There are at most $\log_2(1/s)+1$ negative $i$. For $i>0$ the left side is at most $\log x+t\log\frac{2-t}{1-t}$ with $t=n/(2^iP)$, which is at most $-c<0$ uniformly for large $i$ and $x$ near $x_0$. Thus successive tail ratios are bounded by $e^{-c2^iP}$. So for $x$ in a small interval about $x_0$, the terms with $i<0$ and $i>1$ are negligible, $F_n=T_0(1+o(1))$ locally uniformly for $x<x_0$, and $F_n=T_1(1+o(1))$ for $x>x_0$. Hence
$u_n=\frac1n\log|F_n|$ converges locally uniformly on the two sides to functions of the form $\alpha_-+(\frac1s-1)\log x$ and $\alpha_++(\frac2s-1)\log x$.

If a point $z_0$ with $2|z_0|=x_0$ were in $M_*(f)$, then $F_n\to\infty$ near $z_0$, the $u_n$ would be positive harmonic there, bounded above by Cauchy's estimates, and a subsequence would converge to a harmonic function. It would agree with both functions above on the two sides. By the identity theorem for harmonic functions they would be equal, which is false. So $z_0\notin M_*(f)$. By closedness $|z|=\frac18$ is excluded as well. \qed

\begin{remark}
Theorem \ref{B} describes the part of $M_*(f)$ in $\{d>1\}$ completely. Which open subsets of $\{d<1\}$ can occur remains open here.
\end{remark}

\section*{Acknowledgment of AI assistance}
Anthropic Claude developed the initial argument and draft. OpenAI ChatGPT reviewed the proof, developed the refinements and revised the text.

\end{document}